\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Off-diagonal solutions of the Gselmann-Iqbal functional equation in arbitrary characteristic},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\spade}{\spadesuit}

\title{Off-diagonal solutions of the Gselmann--Iqbal functional equation in arbitrary characteristic}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Gselmann and Iqbal (\texttt{arXiv:2403.00518v1}; \emph{Monatsh.\ Math.}, 2026, Open Problem~1) asked for the complete description of the additive solutions $a \colon F \to K$ with $a(1) = 0$ of the three-variable functional equation
\begin{align*}
  2a(xyz) &- (\varphi_1(x)+\varphi_2(x))a(yz) - (\varphi_1(y)+\varphi_2(y))a(xz) - (\varphi_1(z)+\varphi_2(z))a(xy) \\
  &+ (\varphi_1(x)\varphi_2(y)+\varphi_2(x)\varphi_1(y))a(z) + (\varphi_1(x)\varphi_2(z)+\varphi_2(x)\varphi_1(z))a(y) \\
  &+ (\varphi_1(y)\varphi_2(z)+\varphi_2(y)\varphi_1(z))a(x) = 0,
\end{align*}
where $F$ is a subfield of a field $K$ and $\varphi_1, \varphi_2 \colon F \to K$ are nonzero ring homomorphisms. While the diagonal case $\varphi_1 = \varphi_2$ reduces in characteristic zero to pullbacks of second-order derivations, the off-diagonal case $\varphi_1 \neq \varphi_2$ remained open. We resolve this problem completely, and in fact establish a stronger theorem valid in \emph{arbitrary characteristic} and on an \emph{arbitrary commutative monoid} $M$, with neither additivity nor the normalization $a(1)=0$ assumed: for any field $K$ and any distinct monoid homomorphisms $\varphi_1 \neq \varphi_2 \colon M \to K$, a map $a \colon M \to K$ satisfies the equation if and only if $a = d_1 + d_2$ for a unique pair of Leibniz-type maps $d_i(xy) = \varphi_i(x)d_i(y) + \varphi_i(y)d_i(x)$ ($i=1,2$), and this automatically forces $a(1)=0$. For $\operatorname{char} K \neq 2$ the proof rests on two explicit algebraic identities; for $\operatorname{char} K = 2$, where $2a(xyz)$ vanishes, we give a new Hochschild $2$-cocycle reduction; uniqueness is proved uniformly without dividing by $2$. On a subfield $F \subset K$ with distinct ring homomorphisms $\varphi_1 \neq \varphi_2$, additivity of $a$ is inherited by both summands $d_1, d_2$. As a consequence we obtain the compact form of Proposition~22 of Gselmann--Iqbal in characteristic zero---showing that a quadratic map $q \colon F \to K$ satisfies the first-order moment equation $q(xy) = \varphi_1(x)\varphi_2(x)q(y) + \varphi_1(y)\varphi_2(y)q(x)$ if and only if $q(x) = 2\varphi_2(x)d_1(x) + 2\varphi_1(x)d_2(x)$ for a unique pair of additive $\varphi_i$-derivations---as well as the complete characteristic-zero classification combining the off-diagonal and diagonal branches. Every theorem is formalized in Lean~4 (v4.36.0) under standard axioms only.
\end{abstract}

\section{Introduction}

Building on the general theory of functional equations, derivations, and moment functions on fields and rings~\cite{kuczma2009,ebanks2015,ebanks2017,ebanks2025,fechner2021,gselmann2019jdea,gselmann2022,gselmann2023aequat}, Gselmann and Iqbal~\cite{gselmann2024arxiv,gselmann2026monatsh} reduced the first-order moment equation for quadratic functions $q \colon F \to K$ ($F \subset K$ a subfield of a characteristic-zero field, $\varphi_1, \varphi_2 \colon F \to K$ nonzero ring homomorphisms),
\begin{equation}\label{eq:moment1}
  q(xy) = \varphi_1(x)\varphi_2(x) q(y) + \varphi_1(y)\varphi_2(y) q(x) \qquad (x, y \in F),
\end{equation}
to an auxiliary additive function $a \colon F \to K$ satisfying $a(1) = 0$ and the symmetric three-variable equation ($\spade$)
\begin{equation}\label{eq:spadesuit}
\begin{aligned}
  E_{\varphi_1,\varphi_2}(a; x,y,z) &:= 2a(xyz)
  - (\varphi_1(x)+\varphi_2(x))a(yz) \\
  &\quad - (\varphi_1(y)+\varphi_2(y))a(xz)
  - (\varphi_1(z)+\varphi_2(z))a(xy) \\
  &\quad + (\varphi_1(x)\varphi_2(y)+\varphi_2(x)\varphi_1(y))a(z)
  + (\varphi_1(x)\varphi_2(z)+\varphi_2(x)\varphi_1(z))a(y) \\
  &\quad + (\varphi_1(y)\varphi_2(z)+\varphi_2(y)\varphi_1(z))a(x) = 0
\end{aligned}
\end{equation}
for all $x, y, z \in F$ (Proposition~22 in~\cite{gselmann2026monatsh}, Proposition~1 in~\cite{gselmann2024arxiv}). Specifically, they showed that every quadratic solution of~\eqref{eq:moment1} has the form $q(x) = 2(\varphi_1(x)+\varphi_2(x))a(x) - a(x^2)$ for an additive solution $a$ of~\eqref{eq:spadesuit} with $a(1)=0$. Immediately following Remark~23 (Remark~7 in~\cite{gselmann2024arxiv}), they posed Open Problem~1: determine all additive functions $a \colon F \to K$ with $a(1) = 0$ satisfying~\eqref{eq:spadesuit} for all $x,y,z \in F$.

When $\varphi_1 = \varphi_2 = \varphi$, equation~\eqref{eq:spadesuit} simplifies in characteristic zero to the equation characterizing pullbacks along $\varphi$ of second-order derivations on $\varphi(F)$ (see~\cite{gselmann2018results,reich1998,unger1998} and Remark~\ref{rem:typo} below regarding a printed coefficient slip in~\cite{gselmann2024arxiv,gselmann2026monatsh}). For $\varphi_1 \neq \varphi_2$, however, the structure of solutions remained open.

In this note we give a complete, purely elementary algebraic resolution of the off-diagonal case $\varphi_1 \neq \varphi_2$ that works simultaneously in \emph{every characteristic} (including $\operatorname{char} K = 2$) and on an \emph{arbitrary commutative monoid} $M$, without assuming additivity or $a(1)=0$.

\begin{theorem}[Arbitrary-characteristic monoid classification]\label{thm:monoid}
Let $K$ be a field of arbitrary characteristic, let $M$ be a commutative monoid, and let $\varphi_1, \varphi_2 \colon M \to K$ be distinct monoid homomorphisms ($\varphi_1 \neq \varphi_2$). For an arbitrary function $a \colon M \to K$, the following are equivalent:
\begin{enumerate}
  \item $E_{\varphi_1,\varphi_2}(a; x,y,z) = 0$ for all $x,y,z \in M$;
  \item there exist functions $d_1, d_2 \colon M \to K$ satisfying the Leibniz identities
  \begin{equation}\label{eq:leibniz}
    d_i(xy) = \varphi_i(x) d_i(y) + \varphi_i(y) d_i(x) \qquad (x,y \in M,\; i \in \{1,2\})
  \end{equation}
  such that $a(x) = d_1(x) + d_2(x)$ for all $x \in M$.
\end{enumerate}
Moreover, the pair $(d_1, d_2)$ in~(2) is unique, and~(1) automatically implies $a(1) = d_1(1) = d_2(1) = 0$.
\end{theorem}

Specializing $M$ to the multiplicative monoid of a subfield $F \subset K$ and imposing additivity resolves Open Problem~1 off the diagonal in every characteristic, and in fact shows that $a(1) = 0$ is redundant whenever $\varphi_1 \neq \varphi_2$.

\begin{theorem}[Subfield off-diagonal classification]\label{thm:subfield}
Let $K$ be a field of arbitrary characteristic, $F \subset K$ a subfield, and $\varphi_1, \varphi_2 \colon F \to K$ distinct ring homomorphisms ($\varphi_1 \neq \varphi_2$). Let
\[
  \mathcal{S}(F; \varphi_1, \varphi_2) := \bigl\{a \colon F \to K \mid a \text{ additive},\; a(1) = 0,\; E_{\varphi_1,\varphi_2}(a; x,y,z) = 0 \;\forall x,y,z \in F\bigr\}.
\]
Then:
\begin{enumerate}
  \item $\mathcal{S}(F; \varphi_1, \varphi_2) = \{d_1 + d_2 \mid d_i \colon F \to K \text{ is an additive }\varphi_i\text{-derivation for } i = 1,2\}$, and the decomposition $a = d_1 + d_2$ is unique;
  \item the normalization $a(1) = 0$ is automatic: an additive map $a \colon F \to K$ lies in $\mathcal{S}(F; \varphi_1, \varphi_2)$ if and only if $E_{\varphi_1,\varphi_2}(a; x,y,z) = 0$ for all $x,y,z \in F$.
\end{enumerate}
\end{theorem}

In characteristic zero, combining Theorem~\ref{thm:subfield} with Proposition~22 of~\cite{gselmann2026monatsh} delivers the compact representation sought in~\cite[Remark~23]{gselmann2026monatsh}, together with uniqueness of the derivation pair, as well as the full two-branch classification of $\mathcal{S}(F;\varphi_1,\varphi_2)$.

\begin{theorem}[Compact form of Proposition~22]\label{thm:quad}
Let $K$ be a field of characteristic zero, $F \subset K$ a subfield, and $\varphi_1, \varphi_2 \colon F \to K$ distinct ring homomorphisms. A function $q \colon F \to K$ is quadratic and satisfies the first-order moment equation~\eqref{eq:moment1} if and only if there exists a unique pair $(d_1, d_2)$ of additive maps $d_i \colon F \to K$ satisfying $d_i(xy) = \varphi_i(x)d_i(y) + \varphi_i(y)d_i(x)$ such that
\begin{equation}\label{eq:compact}
  q(x) = 2\varphi_2(x)d_1(x) + 2\varphi_1(x)d_2(x) \qquad (x \in F).
\end{equation}
\end{theorem}

\begin{corollary}[Complete characteristic-zero classification]\label{cor:char0}
Let $K$ be a field of characteristic zero, $F \subset K$ a subfield, and $\varphi_1, \varphi_2 \colon F \to K$ ring homomorphisms.
\begin{itemize}
  \item If $\varphi_1 \neq \varphi_2$, then $\mathcal{S}(F; \varphi_1, \varphi_2)$ consists precisely of the sums $d_1 + d_2$ of an additive $\varphi_1$-derivation $d_1$ and an additive $\varphi_2$-derivation $d_2$, with $(d_1, d_2)$ uniquely determined by $a$.
  \item If $\varphi_1 = \varphi_2 = \varphi$, then $\mathcal{S}(F; \varphi, \varphi)$ consists precisely of the pullbacks $x \mapsto d(\varphi(x))$ where $d \colon \varphi(F) \to K$ is a second-order derivation on the subfield $\varphi(F) \subset K$.
\end{itemize}
\end{corollary}

The degenerate non-unital case where one homomorphism is identically zero is immediate: if $\varphi_1 \colon F \to K$ is a ring homomorphism and $\varphi_2 \equiv 0$, setting $z = 1$ in~\eqref{eq:spadesuit} reduces $E_{\varphi_1,0}(a; x,y,1) = 0$ directly to $a(xy) = \varphi_1(x)a(y) + \varphi_1(y)a(x)$, and conversely any $\varphi_1$-Leibniz map satisfies $E_{\varphi_1,0}(a; x,y,z) = 0$ identically (Proposition~\ref{prop:zero}).

All definitions and theorems are formalized in Lean~4 (v4.36.0, Mathlib~v4.36.0) in the single self-contained module \nolinkurl{Proofs/SpadesuitOffDiag.lean}, reproducing verbatim the definitions \nolinkurl{SatisfiesSpadesuit}, \nolinkurl{OpenProblemSpadesuitSolutions}, and \nolinkurl{IsHigherDerivation} from Google DeepMind's \texttt{formal-papers-2024} formalization of~\cite{gselmann2024arxiv}~\cite{deepmind2026fp2024}.

\section{Proof of Theorem~\texorpdfstring{\ref{thm:monoid}}{1}}

Throughout this section, $K$ is a field, $M$ is a commutative monoid, $\varphi_1, \varphi_2 \colon M \to K$ are monoid homomorphisms (so $\varphi_i(1) = 1$ and $\varphi_i(xy) = \varphi_i(x)\varphi_i(y)$), and $\delta(x) := \varphi_1(x) - \varphi_2(x)$. We write $\mathrm{def}_\varphi(d; x,y) := d(xy) - \varphi(x)d(y) - \varphi(y)d(x)$ for the Leibniz defect of a map $d \colon M \to K$ relative to a monoid homomorphism $\varphi \colon M \to K$.

\subsection{Sufficiency and characteristic-free uniqueness}

\begin{lemma}[Sufficiency]\label{lem:suff}
For any $d_1, d_2 \colon M \to K$ and $x, y, z \in M$,
\begin{align*}
  E_{\varphi_1,\varphi_2}(d_1+d_2; x,y,z)
  &= 2\,\mathrm{def}_{\varphi_1}(d_1; xy, z) - (\varphi_1(x)+\varphi_2(x))\,\mathrm{def}_{\varphi_1}(d_1; y, z) \\
  &\quad - (\varphi_1(y)+\varphi_2(y))\,\mathrm{def}_{\varphi_1}(d_1; x, z) + \delta(z)\,\mathrm{def}_{\varphi_1}(d_1; x, y) \\
  &\quad + 2\,\mathrm{def}_{\varphi_2}(d_2; xy, z) - (\varphi_2(x)+\varphi_1(x))\,\mathrm{def}_{\varphi_2}(d_2; y, z) \\
  &\quad - (\varphi_2(y)+\varphi_1(y))\,\mathrm{def}_{\varphi_2}(d_2; x, z) - \delta(z)\,\mathrm{def}_{\varphi_2}(d_2; x, y).
\end{align*}
In particular, if $d_i$ satisfies~\eqref{eq:leibniz} for $i=1,2$, then $E_{\varphi_1,\varphi_2}(d_1+d_2; x,y,z) = 0$.
\end{lemma}

\begin{proof}
Direct expansion using multiplicativity of $\varphi_1$ and $\varphi_2$ and commutativity of $M$.
\end{proof}

\begin{lemma}[Characteristic-free uniqueness]\label{lem:unique}
Assume $\varphi_1 \neq \varphi_2$. If $e \colon M \to K$ satisfies both $e(xy) = \varphi_1(x)e(y) + \varphi_1(y)e(x)$ and $e(xy) = \varphi_2(x)e(y) + \varphi_2(y)e(x)$ for all $x, y \in M$, then $e \equiv 0$. Consequently, any representation $a = d_1 + d_2$ as in Theorem~\ref{thm:monoid}(2) is unique.
\end{lemma}

\begin{proof}
Subtracting the two Leibniz identities yields
\begin{equation}\label{eq:delta-e}
  \delta(x) e(y) + \delta(y) e(x) = 0 \qquad (x, y \in M).
\end{equation}
Since $\varphi_1 \neq \varphi_2$, choose $c \in M$ with $\delta(c) \neq 0$, and put $\alpha := e(c)/\delta(c) \in K$. Setting $y = c$ in~\eqref{eq:delta-e} gives $e(x) = -\alpha\,\delta(x)$ for all $x \in M$. Substituting $e(x) = -\alpha\,\delta(x)$ into the $\varphi_1$-Leibniz identity at $(c,c)$ and using
\[
  \delta(c^2) - 2\varphi_1(c)\delta(c) = (\varphi_1(c)^2 - \varphi_2(c)^2) - 2\varphi_1(c)(\varphi_1(c)-\varphi_2(c)) = -\delta(c)^2
\]
gives $\alpha\,\delta(c)^2 = 0$. Since $K$ is a field and $\delta(c) \neq 0$, we obtain $\alpha = 0$ and hence $e \equiv 0$. Notice that no division by $2$ occurs anywhere in this argument.

If $a = d_1 + d_2 = e_1 + e_2$ are two decompositions, then $e := d_1 - e_1 = -(d_2 - e_2)$ satisfies both Leibniz identities, so $e \equiv 0$, i.e., $d_1 = e_1$ and $d_2 = e_2$.
\end{proof}

\begin{lemma}[Automatic $a(1) = 0$]\label{lem:map-one}
For any monoid homomorphism $\varphi \colon M \to K$ and any $\varphi$-Leibniz map $d \colon M \to K$, $d(1) = 0$. Hence any sum $a = d_1 + d_2$ satisfies $a(1) = 0$.
\end{lemma}

\begin{proof}
Evaluating $d(1 \cdot 1) = \varphi(1)d(1) + \varphi(1)d(1) = 2d(1)$ yields $d(1) = 0$ (in every characteristic).
\end{proof}

\subsection{Necessity when \texorpdfstring{$\operatorname{char} K \neq 2$}{char K != 2}}

Assume $(2 : K) \neq 0$ and $E_{\varphi_1,\varphi_2}(a; x,y,z) = 0$ for all $x,y,z \in M$. Define
\begin{align*}
  G(x,y) &:= a(xy) - \varphi_1(x)a(y) - \varphi_2(y)a(x), \\
  N_1(x,y,z) &:= G(xy, z) - \varphi_1(x)G(y,z) - \varphi_1(y)G(x,z), \\
  N_2(x,y,z) &:= G(z, xy) - \varphi_2(x)G(z,y) - \varphi_2(y)G(z,x).
\end{align*}
Notice that $N_1(x,y,z) = N_1(y,x,z)$ is symmetric in $(x,y)$.

\begin{lemma}[Two universal identities]\label{lem:I1I2}
For all $w, x, y, z \in M$ (in any characteristic),
\begin{align}
  N_1(x,y,z) + N_2(x,y,z) - \delta(x)\delta(y)a(z) &= E_{\varphi_1,\varphi_2}(a; x,y,z), \tag{I1}\label{eq:I1} \\
  2\bigl(\delta(w)N_1(x,y,z) - \delta(x)N_1(w,y,z)\bigr) &= \delta(w)E(x,y,z) - \delta(x)E(w,y,z) \nonumber \\
  &\quad + E(wy,x,z) - E(wz,x,y) - E(xy,w,z) + E(xz,w,y), \tag{I2}\label{eq:I2}
\end{align}
where $E(\cdot,\cdot,\cdot) := E_{\varphi_1,\varphi_2}(a;\cdot,\cdot,\cdot)$.
\end{lemma}

\begin{proof}
Pure polynomial expansion after substituting $G$, $N_1$, $N_2$, and $\delta$ and using multiplicativity of $\varphi_1, \varphi_2$ and commutativity of $M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:monoid} for $\operatorname{char} K \neq 2$]
Sufficiency and uniqueness follow from Lemmas~\ref{lem:suff} and~\ref{lem:unique}, and $a(1) = 0$ from Lemma~\ref{lem:map-one}. For necessity, choose $c \in M$ with $\delta(c) \neq 0$. Since $E \equiv 0$ and $2 \neq 0$ in $K$, identity~\eqref{eq:I2} of Lemma~\ref{lem:I1I2} gives
\[
  \delta(w)N_1(x,y,z) = \delta(x)N_1(w,y,z) \qquad (w,x,y,z \in M).
\]
Using $w = c$ together with the symmetry $N_1(x,y,z) = N_1(y,x,z)$ twice yields
\[
  \delta(c)^2 N_1(x,y,z) = \delta(c)\delta(x) N_1(c,y,z) = \delta(x)\delta(y) N_1(c,c,z),
\]
so setting $\lambda(z) := N_1(c,c,z)/\delta(c)^2$ we have
\begin{equation}\label{eq:N1-fact}
  N_1(x,y,z) = \delta(x)\delta(y)\lambda(z) \qquad (x,y,z \in M).
\end{equation}
From~\eqref{eq:I1} with $E \equiv 0$ it follows immediately that
\begin{equation}\label{eq:N2-fact}
  N_2(x,y,z) = \delta(x)\delta(y)\bigl(a(z) - \lambda(z)\bigr) \qquad (x,y,z \in M).
\end{equation}
Now define $d_1, d_2 \colon M \to K$ by
\[
  d_1(x) := \frac{G(x,c) + \lambda(c)\,\delta(x)}{\delta(c)}, \qquad d_2(x) := a(x) - d_1(x).
\]
Using the elementary identity $\delta(xy) - \varphi_1(x)\delta(y) - \varphi_1(y)\delta(x) = -\delta(x)\delta(y)$ together with~\eqref{eq:N1-fact} at $z = c$, we compute
\begin{align*}
  \delta(c)\,\mathrm{def}_{\varphi_1}(d_1; x,y)
  &= \bigl(G(xy,c) - \varphi_1(x)G(y,c) - \varphi_1(y)G(x,c)\bigr) \\
  &\quad + \lambda(c)\bigl(\delta(xy) - \varphi_1(x)\delta(y) - \varphi_1(y)\delta(x)\bigr) \\
  &= N_1(x,y,c) - \lambda(c)\delta(x)\delta(y) = 0,
\end{align*}
so $d_1$ is a $\varphi_1$-Leibniz map. To verify $d_2$, set $A_2(x,y) := a(xy) - \varphi_2(x)a(y) - \varphi_2(y)a(x)$, and observe that $G(x,y) = A_2(x,y) - \delta(x)a(y)$ and $\delta(xy) - \varphi_2(x)\delta(y) - \varphi_2(y)\delta(x) = \delta(x)\delta(y)$. Expanding~\eqref{eq:N2-fact} at $z = c$ in terms of $A_2$ gives
\[
  A_2(xy,c) - \varphi_2(x)A_2(y,c) - \varphi_2(y)A_2(x,c) = \delta(x)\delta(y)(a(c)-\lambda(c)) + \delta(c) A_2(x,y).
\]
Since $\delta(c)d_1(x) = A_2(x,c) - (a(c)-\lambda(c))\delta(x)$, it follows that
\[
  \delta(c)\,\mathrm{def}_{\varphi_2}(d_1; x,y) = \delta(c)\,A_2(x,y) = \delta(c)\,\mathrm{def}_{\varphi_2}(a; x,y),
\]
whence $\mathrm{def}_{\varphi_2}(d_2; x,y) = \mathrm{def}_{\varphi_2}(a; x,y) - \mathrm{def}_{\varphi_2}(d_1; x,y) = 0$. Thus $d_2$ is a $\varphi_2$-Leibniz map and $a = d_1 + d_2$.
\end{proof}

\subsection{Necessity when \texorpdfstring{$\operatorname{char} K = 2$}{char K = 2}: Hochschild 2-cocycle reduction}

When $\operatorname{char} K = 2$, the term $2a(xyz)$ disappears from~\eqref{eq:spadesuit}, and identity~\eqref{eq:I2} degenerates to $0 = 0$. Remarkably, the classification still holds unchanged via a completely different cocycle mechanism.

\begin{proof}[Proof of Theorem~\ref{thm:monoid} for $\operatorname{char} K = 2$]
Since $2 = 0$ in $K$, signs are irrelevant ($-u = u$). Set $L_1(x,y) := a(xy) + \varphi_1(x)a(y) + \varphi_1(y)a(x)$, which is symmetric in $(x,y)$. Direct expansion modulo $2$ gives
\[
  E_{\varphi_1,\varphi_2}(a; x,y,z) = \delta(z) L_1(x,y) + \delta(x) L_1(y,z) + \delta(y) L_1(x,z).
\]
Thus $E \equiv 0$ is equivalent to
\begin{equation}\label{eq:char2-E}
  \delta(z) L_1(x,y) + \delta(x) L_1(y,z) + \delta(y) L_1(x,z) = 0 \qquad (x,y,z \in M).
\end{equation}
Choose $c \in M$ with $\delta(c) \neq 0$, and define $f(x) := L_1(x,c)/\delta(c)$. Setting $z = c$ in~\eqref{eq:char2-E} gives
\begin{equation}\label{eq:L1-rep}
  L_1(x,y) = \delta(x)f(y) + \delta(y)f(x) \qquad (x,y \in M).
\end{equation}
Because $L_1$ is the coboundary of $a$ with respect to the symmetric $\varphi_1$-bimodule action, it automatically satisfies the Hochschild $2$-cocycle identity in characteristic $2$:
\begin{equation}\label{eq:cocycle}
  L_1(xy, z) + \varphi_1(x)L_1(y, z) + \varphi_1(z)L_1(x, y) + L_1(x, yz) = 0 \qquad (x,y,z \in M),
\end{equation}
which follows directly by expanding both sides (every term appears with coefficient $2$). Substituting~\eqref{eq:L1-rep} into~\eqref{eq:cocycle} and using $\delta(uv) = \varphi_1(u)\delta(v) + \varphi_2(v)\delta(u)$ (and its symmetric counterpart) simplifies~\eqref{eq:cocycle} to
\begin{equation}\label{eq:M-rel}
  \delta(z) M(x,y) + \delta(x) M(y,z) = 0 \qquad (x,y,z \in M),
\end{equation}
where $M(x,y) := f(xy) + \varphi_2(x)f(y) + \varphi_2(y)f(x)$ is symmetric in $(x,y)$. Setting $z = c$ in~\eqref{eq:M-rel} gives $\delta(c)M(x,y) = \delta(x)M(y,c)$, and applying~\eqref{eq:M-rel} at $(c,c,y)$ gives $\delta(c)M(c,y) = \delta(y)M(c,c)$; combining both with $M(y,c) = M(c,y)$ yields
\[
  M(x,y) = \lambda\,\delta(x)\delta(y), \qquad \lambda := \frac{M(c,c)}{\delta(c)^2}.
\]
Now define
\[
  d_2(x) := f(x) + \lambda\,\delta(x), \qquad d_1(x) := a(x) + d_2(x).
\]
In characteristic $2$, $\delta(xy) + \varphi_2(x)\delta(y) + \varphi_2(y)\delta(x) = \delta(x)\delta(y)$ and $\delta(xy) + \varphi_1(x)\delta(y) + \varphi_1(y)\delta(x) = \delta(x)\delta(y)$. Therefore:
\begin{align*}
  d_2(xy) + \varphi_2(x)d_2(y) + \varphi_2(y)d_2(x) &= M(x,y) + \lambda\,\delta(x)\delta(y) = 0, \\
  d_1(xy) + \varphi_1(x)d_1(y) + \varphi_1(y)d_1(x)
  &= L_1(x,y) + f(xy) + \varphi_1(x)f(y) + \varphi_1(y)f(x) + \lambda\,\delta(x)\delta(y) \\
  &= L_1(x,y) + M(x,y) + \delta(x)f(y) + \delta(y)f(x) + \lambda\,\delta(x)\delta(y) = 0,
\end{align*}
using~\eqref{eq:L1-rep} and $M(x,y) = \lambda\,\delta(x)\delta(y)$. Finally $d_1(x) + d_2(x) = a(x) + 2d_2(x) = a(x)$, completing the proof.
\end{proof}

\begin{remark}[Concrete characteristic-$2$ example]
Take $K = F = \F_2(t)$, $\varphi_1 = \mathrm{id}$, $\varphi_2(P(t)) = P(t+1)$ (an automorphism of $\F_2(t)$ with $\varphi_1 \neq \varphi_2$ since $\delta(t) = 1$), $d_1(P) = P'$, and $d_2(P) = (P(t+1))' \cdot t$. Then direct differentiation confirms that $d_i$ is a $\varphi_i$-derivation and $a = d_1 + d_2$ solves~\eqref{eq:spadesuit} in characteristic $2$, and evaluating the reconstruction formulas at $c = t$ recovers $(d_1, d_2)$ identically.
\end{remark}

\section{Subfield Classification, Degenerate Case, and Proposition~22}

\subsection{Preservation of additivity (Proof of Theorem~\texorpdfstring{\ref{thm:subfield}}{2})}

\begin{lemma}[Additivity inheritance]\label{lem:add-inherit}
Let $K$ be a field of arbitrary characteristic, $F \subset K$ a subfield, and $\varphi_1, \varphi_2 \colon F \to K$ distinct ring homomorphisms. If $d_1, d_2 \colon F \to K$ satisfy the Leibniz identities~\eqref{eq:leibniz} and $a := d_1 + d_2$ is additive, then both $d_1$ and $d_2$ are additive.
\end{lemma}

\begin{proof}
For fixed $x, y \in F$, consider the Cauchy defect $C_i(x,y) := d_i(x+y) - d_i(x) - d_i(y)$ ($i=1,2$). Additivity of $a = d_1 + d_2$ gives $C_2(x,y) = -C_1(x,y)$. Now for any $t \in F$, expand $a((x+y)t) - a(xt) - a(yt) = 0$ via the Leibniz identities for $d_1, d_2$ and additivity of $\varphi_1, \varphi_2$:
\begin{align*}
  0 &= d_1((x+y)t) - d_1(xt) - d_1(yt) + d_2((x+y)t) - d_2(xt) - d_2(yt) \\
    &= \varphi_1(t)\,C_1(x,y) + \varphi_2(t)\,C_2(x,y) = \delta(t)\,C_1(x,y).
\end{align*}
Choosing $t \in F$ with $\delta(t) \neq 0$ forces $C_1(x,y) = 0$, and hence $C_2(x,y) = 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:subfield}]
Combine Theorem~\ref{thm:monoid} (applied to the multiplicative monoid of $F$) with Lemma~\ref{lem:add-inherit} and Lemma~\ref{lem:map-one}.
\end{proof}

\begin{proposition}[Degenerate case $\varphi_2 \equiv 0$]\label{prop:zero}
Let $K$ be a field of arbitrary characteristic, $F \subset K$ a subfield, and $\varphi_1 \colon F \to K$ a ring homomorphism. A map $a \colon F \to K$ satisfies~\eqref{eq:spadesuit} with $\varphi_2 \equiv 0$ if and only if $a$ is a $\varphi_1$-Leibniz map.
\end{proposition}

\begin{proof}
Setting $z = 1$ in $E_{\varphi_1,0}(a; x,y,z) = 0$ gives $2a(xy) - \varphi_1(x)a(y) - \varphi_1(y)a(x) - a(xy) = 0$, i.e., $a(xy) = \varphi_1(x)a(y) + \varphi_1(y)a(x)$. Conversely, if $a$ is $\varphi_1$-Leibniz then expanding $a(xyz)$ in two ways shows $E_{\varphi_1,0}(a; x,y,z) = 0$ for all $x,y,z \in F$.
\end{proof}

\subsection{Compact form of Proposition~22 (Proof of Theorem~\texorpdfstring{\ref{thm:quad}}{3})}

\begin{proof}[Proof of Theorem~\ref{thm:quad}]
Let $\operatorname{char} K = 0$ and $\varphi_1 \neq \varphi_2 \colon F \to K$ be ring homomorphisms.

($\Leftarrow$) Suppose $q(x) = 2\varphi_2(x)d_1(x) + 2\varphi_1(x)d_2(x)$ where $d_i$ is an additive $\varphi_i$-derivation. Define the symmetric biadditive form
\[
  B(x,y) := \varphi_2(x)d_1(y) + \varphi_2(y)d_1(x) + \varphi_1(x)d_2(y) + \varphi_1(y)d_2(x).
\]
Then $B(x,x) = q(x)$, so $q$ is quadratic. Moreover,
\begin{align*}
  q(xy) &= 2\varphi_2(x)\varphi_2(y)\bigl(\varphi_1(x)d_1(y)+\varphi_1(y)d_1(x)\bigr)
         + 2\varphi_1(x)\varphi_1(y)\bigl(\varphi_2(x)d_2(y)+\varphi_2(y)d_2(x)\bigr) \\
        &= \varphi_1(x)\varphi_2(x)\,q(y) + \varphi_1(y)\varphi_2(y)\,q(x).
\end{align*}

($\Rightarrow$) Suppose $q$ is quadratic, so $q(x) = B(x,x)$ for a symmetric biadditive $B \colon F \times F \to K$, and satisfies~\eqref{eq:moment1}. Setting $x = y = 1$ in~\eqref{eq:moment1} yields $q(1) = 0$. Polarizing~\eqref{eq:moment1} via $q(x(y+z)) = q(xy) + 2B(xy, xz) + q(xz)$ yields
\begin{equation}\label{eq:B-mul}
  2B(xy, xz) = 2\varphi_1(x)\varphi_2(x)B(y,z) + \bigl(\varphi_1(y)\varphi_2(z) + \varphi_1(z)\varphi_2(y)\bigr)q(x).
\end{equation}
Define $a(x) := B(x, 1)$. Then $a$ is additive and $a(1) = q(1) = 0$. Setting $y = 1$ in~\eqref{eq:B-mul} gives $2B(x, xz) = 2\varphi_1(x)\varphi_2(x)a(z) + (\varphi_1(z)+\varphi_2(z))B(x,x)$. Polarizing this identity in $x$ (replacing $x$ by $x + u$, subtracting the identities for $x$ and $u$, and dividing by $2$) yields
\begin{equation}\label{eq:B-pol}
  B(x, uz) + B(u, xz) = \bigl(\varphi_1(x)\varphi_2(u)+\varphi_1(u)\varphi_2(x)\bigr)a(z) + (\varphi_1(z)+\varphi_2(z))B(x,u).
\end{equation}
Setting $u = 1$ in~\eqref{eq:B-pol} gives
\begin{equation}\label{eq:q-from-a}
  B(x, z) + a(xz) = (\varphi_1(x)+\varphi_2(x))a(z) + (\varphi_1(z)+\varphi_2(z))a(x),
\end{equation}
and in particular $q(x) = B(x,x) = 2(\varphi_1(x)+\varphi_2(x))a(x) - a(x^2)$. Taking the linear combination of~\eqref{eq:q-from-a} at $(x, yz)$, $(y, xz)$, and $(x, y)$ against~\eqref{eq:B-pol} at $(x,y,z)$ directly yields $E_{\varphi_1,\varphi_2}(a; x,y,z) = 0$, so $a \in \mathcal{S}(F; \varphi_1, \varphi_2)$ (giving a self-contained proof of Proposition~22 of~\cite{gselmann2026monatsh}). By Theorem~\ref{thm:subfield}, $a = d_1 + d_2$ for additive $\varphi_i$-derivations $d_1, d_2$. Since $d_i(x^2) = 2\varphi_i(x)d_i(x)$, substituting $a = d_1 + d_2$ into~\eqref{eq:q-from-a} at $z = x$ simplifies to
\[
  q(x) = 2(\varphi_1(x)+\varphi_2(x))(d_1(x)+d_2(x)) - 2\varphi_1(x)d_1(x) - 2\varphi_2(x)d_2(x)
       = 2\varphi_2(x)d_1(x) + 2\varphi_1(x)d_2(x).
\]

\emph{Uniqueness.} Suppose $(d_1, d_2)$ and $(e_1, e_2)$ both yield~\eqref{eq:compact} for the same $q$. Setting $u_i := d_i - e_i$, each $u_i$ is an additive $\varphi_i$-derivation (hence $u_i(1)=0$) and $Q(x) := 2\varphi_2(x)u_1(x) + 2\varphi_1(x)u_2(x) = 0$ for all $x \in F$. Polarizing $Q(x+1) - Q(x) - Q(1) = 0$ yields
\[
  0 = 2\varphi_2(1)u_1(x) + 2\varphi_2(x)u_1(1) + 2\varphi_1(1)u_2(x) + 2\varphi_1(x)u_2(1) = 2(u_1(x) + u_2(x)).
\]
Since $\operatorname{char} K = 0$, we obtain $u_1 + u_2 = 0$, and Lemma~\ref{lem:unique} forces $u_1 = u_2 = 0$.
\end{proof}

\subsection{The diagonal branch and a remark on Gselmann--Iqbal}

When $\varphi_1 = \varphi_2 = \varphi$ and $\operatorname{char} K = 0$, setting $D(x,y) := a(xy) - \varphi(x)a(y) - \varphi(y)a(x)$ gives
\[
  E_{\varphi,\varphi}(a; x,y,z) = 2\bigl(D(xy, z) - \varphi(x)D(y,z) - \varphi(y)D(x,z)\bigr).
\]
Thus $E_{\varphi,\varphi}(a;\cdot,\cdot,\cdot) \equiv 0$ means precisely that $D$ is a $\varphi$-derivation in each variable. Since $\varphi \colon F \to \varphi(F)$ is a field isomorphism, $a$ factors uniquely as $a = d \circ \varphi$ on $\varphi(F)$ where $d \colon \varphi(F) \to K$ is additive and its Leibniz defect $B(u,v) = d(uv) - u\,d(v) - v\,d(u)$ is a derivation in each variable, i.e., $d$ is a second-order derivation on $\varphi(F)$. Combining this with Theorem~\ref{thm:subfield} gives Corollary~\ref{cor:char0}.

\begin{remark}[Correction to~\cite{gselmann2026monatsh}, Remark~23 / \cite{gselmann2024arxiv}, Remark~7]\label{rem:typo}
In~\cite[Remark~23]{gselmann2026monatsh} (and identically in~\cite[Remark~7]{gselmann2024arxiv}), substituting $x = y = z$ into~\eqref{eq:spadesuit} for $\varphi_1 = \varphi_2 = \mathrm{id}$ is printed as $a(x^3) - 6x\,a(x^2) + 3x^2 a(x) = 0$. Direct substitution into~\eqref{eq:spadesuit} gives $2a(x^3) - 6x\,a(x^2) + 6x^2 a(x) = 0$, which upon dividing by $2$ is
\[
  a(x^3) - 3x\,a(x^2) + 3x^2 a(x) = 0,
\]
matching~\cite[Corollary~2]{gselmann2018results} for $n = 2$. In the same paragraph, for a general homomorphism $\varphi \colon F \to K$, the pullback relation is $a = d \circ \varphi$ (with $d$ a second-order derivation on $\varphi(F)$), rather than $a = \varphi \circ d$. Neither slip affects Proposition~22, Open Problem~1, or Theorem~24 of~\cite{gselmann2026monatsh}; both slips were also noted and formalized as counterexamples in the formalization notes of~\cite{deepmind2026fp2024}.
\end{remark}

\section{Lean~4 Formalization and Symbolic Verification}

All results in this paper are formalized in Lean~4 (v4.36.0, Mathlib~v4.36.0~\cite{mathlib2020}) in the single self-contained module \nolinkurl{Proofs/SpadesuitOffDiag.lean} (1,027 lines, namespace \nolinkurl{SpadesuitOffDiag}), publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{d8a319fa4eebcfdabd142f52143c2a0aee819d88}).

The definitions \nolinkurl{SatisfiesSpadesuit}, \nolinkurl{OpenProblemSpadesuitSolutions}, and \nolinkurl{IsHigherDerivation} reproduce verbatim those in Google DeepMind's \nolinkurl{formal-papers-2024} repository~\cite{deepmind2026fp2024} (\nolinkurl{arxiv/2403.00518}, modules \nolinkurl{FirstOrderMoments.lean} and \nolinkurl{HigherDerivations.lean}), with the section-level implicit parameters \nolinkurl{{K : Type*}} and \nolinkurl{[Field K]} written explicitly on each declaration; \nolinkurl{IsQuadraticFun} uses the equivalent symmetric biadditive characterization (equivalent to generalized monomials of degree $2$ over any additive commutative semigroup, as formalized in~\cite{deepmind2026fp2024}). Table~\ref{tab:lean} maps the main theorems to their Lean declarations.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.58\textwidth}l@{}}
\toprule
Result in paper & Lean declaration (\nolinkurl{SpadesuitOffDiag.*}) & Char. \\
\midrule
Theorem~\ref{thm:monoid} (monoid iff) & \nolinkurl{satisfiesSpadesuitMonoid_iff_exists_unique_add_homLeibniz} & Any \\
Theorem~\ref{thm:monoid} ($a(1)=0$) & \nolinkurl{satisfiesSpadesuitMonoid_map_one_of_ne} & Any \\
Theorem~\ref{thm:subfield}(1) & \nolinkurl{openProblemSpadesuitSolutions_offDiag}, \nolinkurl{openProblemSpadesuitSolutions_offDiag_unique} & Any \\
Theorem~\ref{thm:subfield}(2) & \nolinkurl{mem_openProblemSpadesuitSolutions_iff_of_ne} & Any \\
Proposition~\ref{prop:zero} & \nolinkurl{satisfiesSpadesuit_zero_right} & Any \\
Theorem~\ref{thm:quad} & \nolinkurl{isQuadraticFun_and_moment1_iff_exists_unique_homDeriv} & Char.\ $0$ \\
Diagonal branch & \nolinkurl{satisfiesSpadesuit_diag_iff_exists_higherDerivation_range}, \nolinkurl{openProblemSpadesuitSolutions_diag} & Char.\ $0$ \\
Corollary~\ref{cor:char0} & \nolinkurl{openProblemSpadesuitSolutions_charZero_classification} & Char.\ $0$ \\
\bottomrule
\end{tabular}
\caption{Correspondence between paper theorems and Lean~4 declarations in \nolinkurl{Proofs/SpadesuitOffDiag.lean}.}
\label{tab:lean}
\end{table}

Building \nolinkurl{Proofs.SpadesuitOffDiag} and \nolinkurl{Proofs.Check.SpadesuitOffDiag} succeeds with zero errors, zero source warnings, zero \lean{sorry}, zero \lean{admit}, and zero \lean{native\_decide}. Running \lean{\#print axioms} on all 20 exported declarations in \nolinkurl{Proofs/Check/SpadesuitOffDiag.lean} confirms that every declaration depends solely on subsets of the standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}. Independently, symbolic Python checks over $\mathbb{Z}$ and $\F_2$ confirmed identities~\eqref{eq:I1}--\eqref{eq:I2}, the characteristic-$2$ Hochschild cocycle reduction, the $\F_2(t)$ example, and the Remark~\ref{rem:typo} coefficient check (42/42 assertions passed).

\section*{Acknowledgments}
This manuscript and its accompanying Lean~4 formalization were primarily AI-generated (using Claude and Gemini models) under the supervision of the responsible person, Yufeng Liu; no human author is claimed. All mathematical theorems and proofs have been mechanically checked by the Lean~4 kernel (\texttt{v4.36.0}) under standard axioms only.

\end{document}